\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{163854}
\definecolor{sea}{HTML}{006859}
\hypersetup{pdftitle={Polynomial-size index graphs for entropy objectives},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=sea,linkcolor=ink,urlcolor=sea}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\allowdisplaybreaks[1]
\begin{document}
\title{Polynomial-size index graphs for entropy objectives}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
Given a list of rational linear forms in joint entropies, maximize their minimum at total entropy one. We encode the answer as an affine function of the asymptotic broadcast rate of one directed single-unicast graph. The graph is polynomial in the binary description of the list. A sequence of three-coordinate extensions reads a coefficient one bit at a time. A cycle of recovery requirements takes the minimum without forming a Cartesian product of the branches.

The same graph and affine function work for almost-entropic profiles, linear ranks over each finite field, the closure allowing fields to vary, and polymatroids. As an example, the graph for a Zhang--Yeung inequality has a gap of exactly $1/128$ between its broadcast rate and its Shannon bound.
\end{abstract}
\section{From a list of inequalities to a graph}

Let $V$ be a nonempty finite set of sites, listed explicitly. Give a nonempty list of forms
\[
        F_i(h)=\sum_{A\subseteq V} q_{iA}h(A),\qquad q_{iA}\in\mathbb Q .
\]
We count all site names, list entries, subset descriptions and bits of the signed numerators and positive denominators. We omit empty sets, combine repeated terms in each form and allow zero forms. For a family $K$ of profiles on $V$ put
\begin{equation}\label{eq:R}
               R_K=\max_{h\in K,\ h(V)=1}\min_i F_i(h).
\end{equation}
This normalization permits negative answers. For instance $-h(V)$ alone has value $-1$.

\lead{The four families.}
An entropy profile gives the joint entropies of subsets of a finite family of finite-valued random variables, in bits. A linear rank profile over a finite field $F$ gives the dimensions of projections of one subspace of a product of finite-dimensional $F$-spaces onto the indicated factors. Use the following choices of $K$.
\begin{enumerate}
\item The almost-entropic cone, the closure of nonnegative multiples of entropy profiles.
\item The closure of nonnegative multiples of linear rank profiles over a fixed finite field $F$.
\item The closure of the union of the preceding linear families over all finite fields.
\item All polymatroids, meaning increasing submodular set functions with $h(\varnothing)=0$.
\end{enumerate}
Submodularity means $h(A\cup B)+h(A\cap B)\le h(A)+h(B)$. All four families are closed under nonnegative scaling and consist of polymatroids. Their sections in \eqref{eq:R} are nonempty and compact. No convexity of the varying-field family is needed.

\lead{Graph quantities.}
A directed loopless graph has one independent $t$-bit message per vertex. Each vertex wants its own message given the messages at its out-neighbors and one common broadcast. The unrestricted zero-error rate is the infimum of $\log_2 M/t$ over $t\ge1$ and valid codes with $M$ broadcast values. For the vector-linear rate over $F$ take messages in $F^t$, use a linear broadcast and divide its dimension by $t$. Take the infimum of those rates for varying fields.

For the fourth quantity use the Shannon lower bound. On the vertex set of size $v$, maximize $h(\text{all})$ over polymatroids with singleton ranks at most one and $h(j\mid B_j)=0$ for each vertex $j$ with out-neighbors $B_j$. Subtract the maximum from $v$. Here and below $h(A\mid B)=h(A\cup B)-h(B)$. Denote the graph quantity in each case by $\beta_K$.

\begin{theorem}\label{th:main}
In polynomial time one can construct one directed single-unicast graph $G$ and rational numbers $a,b$ with $b>0$ such that, simultaneously for the four choices above,
\begin{equation}\label{eq:main}
                         \beta_K(G)=a-bR_K .
\end{equation}
\end{theorem}

In particular $R_K>0$ if and only if $\beta_K(G)<a$. Thus one graph tests whether a profile makes all forms strictly positive. Another use is distance to a normalized family. For a rational target $z$ on selected coordinates $A$, include both signs of $h(A)-z_Ah(V)$ for each specified coordinate. Then $-R_K$ is the least maximum absolute error there. The theorem gives a size bound on the graph. It implies neither a polynomial coding width nor a polynomial lower bound on $b$.

\subsection{What changes from previous reductions}

The working manuscript \citet[\S6.3, (13) and (13a)]{AN} already encodes a maximum of a minimum of entropy forms by index coding. Its construction uses conditional costs, spare storage and an index for the whole tuple. In its notation, $b'$ branches with $p$ costs and parameter $D'$ use an array with $[p(D'+1)]^{b'}$ positions. Integer coefficients also enter through repeated terms. That manuscript uses $h(V)\le1$, appropriate for its validity test, and derives numerical equivalences. Its \S\S2.2 and 5.1 give the exact single-unicast replacement used here, including the linear cases.

There is a closer precedent in \citet[\S6.7, (14c) and its proof]{AN}. One parity constraint already avoids the product over branches. The construction optimizes a minimum of integer forms under singleton bounds. It uses $2k'(|V|+p')$ original messages for $k'$ rows and $p'$ expanded columns. The same graph works for unrestricted codes and each fixed field, and the formula passes to varying fields. It even gives an exact distance construction for the full closures. The row and column counts there still depend on coefficient multiplicities.

Our size bound is polynomial in the \emph{bit length} of the rational input. We reuse all previous coordinates when halving a coefficient, and share one string through a cycle of decoders. A strict slope inequality forces $h(V)=1$ even for negative optima. We also track the Shannon relaxation on the same graph.

\citet[Theorems 1, 2 and 5]{CG} give earlier dualities between profiles, network coding and its linear programming bound. \citet[Appendix A]{Chen} proves undecidability of strictly improving a supplied index code using a balanced form, repeated terms and conditional filling costs. We make no new undecidability claim. Non-Shannon separations are known in unicast index coding \citep{SJ} and graph guessing \citep{Baber}. Our example transfers a specified objective and its relaxation to a graph with a calculable gap.

\section{Building the storage problem}

For now allow several recovery requests per coordinate. Each request $(j,B)$ requires the value at $j$ to be determined by the values on $B$, with $j\notin B$. A storage set is a nonempty set of valid words on which all these determinations hold. With $m$ coordinates in a common alphabet of size $2^t$, let $\gamma$ be the supremum of $\log_2|\mathcal C|/t$ for storage sets $\mathcal C$, over all positive widths $t$. For a fixed field take the supremum of $\dim\mathcal C/t$ for storage subspaces over $F$ with $t$ symbols per coordinate. Use the supremum over fields for the varying-field case. For polymatroids maximize the total rank with unit singleton bounds and the indicated determinations. We use $\gamma_K$ for the corresponding quantity.

The uniform law on a storage set gives a feasible polymatroid after dividing entropies by $t$. For a subspace take projection ranks divided by $t$. We use $H$ for any such normalized function or a feasible polymatroid. Write $X_A$ for a group of base coordinates and $X=X_V$. To give data $T$ \emph{capacity $k$ given $B$}, introduce $k$ distinct fresh helper coordinates. Require every helper from $(T,B)$ and every member of $T$ from the helpers and $B$. Thus $H(T\mid B)\le k$. We omit $B$ when empty. A list of several outputs always denotes separate single-coordinate requests.

\subsection{One unit and one halving}

Give $X$ capacity one, so $x=H(X)\le1$. The other coordinates consist of payloads and their helpers. We control the rank of payloads conditional on $X$. All helpers are determined by $X$ and the payloads together.

For disjoint $A,B\subseteq V$ make a fresh one-coordinate payload $U$. Give $(U,X_A)$ capacity one given $X_B$. This yields the unit bound
\begin{equation}\label{eq:unit}
 H(U\mid X)\le H(U\mid X_A,X_B)\le 1-H(X_A\mid X_B)=u.
\end{equation}
In particular $A=B=\varnothing$ gives a free unit. Taking lists together adds their bounds by conditional subadditivity.

\begin{lemma}\label{lem:half}
Suppose a payload list $T$ has bound $k+v$ with $k$ a known nonnegative integer and $0\le v\le2$. Introduce fresh payloads $Y,Z,W$ and give
\[
       (T,Y,Z),\quad (Y,W),\quad (Z,W)
       \qquad\text{capacities}\qquad k+2,\quad 1,\quad 1
\]
respectively. The enlarged list has bound $k+2+v/2$.
\end{lemma}
\begin{proof}
Condition throughout on $X$. The joint rank of the enlarged list is at most $H(T,Y,Z)+H(W\mid Y)$ and also at most $H(T)+H(Y)+H(Z,W)$. Adding gives
\[
         2H(T,Y,Z,W)\le H(T)+H(T,Y,Z)+H(Y,W)+H(Z,W).
\]
Use the capacities. For later realization, retain all of $T$ and assign $1-v/2$ new units to each of $Y,Z$ and $v/2$ to $W$. Each assignment is between zero and one and all three capacities fit.
\end{proof}

For $0\le c<2^L$ start with no payload. Read the $L$ bits of $c$ from least significant to most significant. At bit $j$, starting at $j=0$, append a fresh unit of type \eqref{eq:unit} if the bit $b_j$ is one. Then apply Lemma~\ref{lem:half} with $k=2j$. The fractional bound starts at zero and changes by
\[
                        v\longmapsto (v+b_ju)/2 .
\]
The input to each halving is in $[0,2]$. The final bound is $2L+cu/2^L$. A previous list is used once at the next step, including its original coordinates.

\subsection{Sharing across the list}

Clear denominators by a positive integer $d$. Write $dF_i(h)=\sum_A c_{iA}h(A)$. Put $P_i=\sum_A(c_{iA})_+$, $N_i=\sum_A(-c_{iA})_+$ and $N=\max_i N_i$. Take $D=2^L$ with the least $L\ge1$ such that $D>\max_i(P_i+N_i)$.

For each nonzero coefficient make a weighted list as above, using $c=|c_{iA}|$. For positive coefficients use the unit with data $X_{V\setminus A}$ and side $X_A$, worth $1-x+h(A)$, where $h(A)=H(X_A)$. For negative coefficients use data $X_A$ with no side, worth $1-h(A)$. If $N-N_i>0$, add one more weighted list of free units with numerator $N-N_i$. Let $r_i$ count these lists, including the extra one if used, and set
\[
                     k=1+2L\max_i r_i .
\]
Add $k-2Lr_i$ individual free units to branch $i$. Its full payload $T_i$ then satisfies
\begin{equation}\label{eq:branch}
              H(T_i\mid X)\le k+\frac{N+dF_i(h)+P_i(1-x)}{D}.
\end{equation}
Every branch has at least one coordinate. Only payloads, never helpers, occur in these lists.

If there are at least two branches require each member of $T_i$ from the preceding $T_{i-1}$, cyclically. With just one branch add nothing. Thus any branch determines all payloads. The total rank is bounded by $x$ plus the smallest right side of \eqref{eq:branch}.

For $x>0$ put $g=h/x$. If $x=0$ we have $h=0$ and may choose any normalized $g$ in the appropriate family. In either case $h=xg$. Along this ray the bound for each branch, including $x$, has slope
\[
      1+(dF_i(g)-P_i)/D \ \ge\ 1-(N_i+P_i)/D \ >\ 0 .
\]
Evaluation at one, followed by maximization over $g$, gives
\begin{equation}\label{eq:gamma}
                     \gamma_K\le 1+k+(N+dR_K)/D .
\end{equation}
The argument for a subspace uses the profile of that very space over its own field.

\section{Realizing the storage bound}

Fix a profile for the base coordinates, with $x\le1$. Within each branch, before any sharing across branches, allocate independent free information of amount $u$ to each selected unit \eqref{eq:unit}, and use the allocations of Lemma~\ref{lem:half} at every step. This is for now a list of nonnegative real lengths, each at most one, indexed by the payload coordinates. The sum in each branch equals its bound \eqref{eq:branch}. The sum on any pure capacity list is at most its capacity.

\lead{One common string.}
In a width-$t$ implementation multiply these lengths by $t$ and round each down. Let $w$ be the smallest rounded branch total. Use just one fresh string of length $w$, independent of the base. In each branch separately place its allocated intervals consecutively from position one and copy the corresponding parts of this string, filling positions past $w$ with zeros. Every branch then determines the whole string. Within any one branch the intervals are disjoint. Decreasing the lengths used for free information never harms a capacity. Pure capacity helpers just store the indicated payloads consecutively, padded as needed. The total rounding loss is bounded by the number of payload coordinates for this fixed problem.

\subsection{Finite alphabets}

We spell out the approximation to avoid assuming arbitrary entropies are logarithms of table sizes. The normalized almost-entropic section is the closure of the ratios of finite entropy profiles to their positive total entropies, by continuity of division at total one. Approximate a finite law by rational laws on its support. For one such rational law, take all words of a fixed joint type given by that law, with length $s$ tending to infinity through denominator multiples. Use the uniform distribution on this table of $M$ words. Every projection is uniform on the induced type class, since coordinate permutations act transitively on the projected words and preserve the whole table. The same argument makes the number of possible $X_A$ words given a supported $X_B$ word constant, with logarithm equal to the conditional entropy.

Take $t=\lceil\log_2 M\rceil$. The table ordinal fits in the joint helper and every coordinate fits in $t$ bits. By the multinomial formula and Stirling's estimate the log-size of each projected type class is $s$ times its entropy plus $O(\log s)$ for the fixed alphabet. Thus $t$ grows, $x\to1$ and the normalized table profiles approach the desired ratio.

Use the actual table profile for the allocation. If a conditional fiber has size $M_{A|B}$, the integer
\[
                   t-\lfloor tu\rfloor\ \ge\ \log_2 M_{A|B}
\]
suffices for the index of the $X_A$ word given $X_B$. Store that index and the assigned bits of $U$ in the unit helper. This meets both directions of the requests. There are $M2^w$ distinct storage words, since the base and any branch recover the chosen table row and the fresh string. Taking limits and then approximating a maximizer gives equality in \eqref{eq:gamma}.

\subsection{Linear ranks}

For a nonzero subspace use its dimension as $t$, enlarging by direct powers to remove rounding errors. Each projected group of base symbols can be stored in $t$ field symbols by a linear embedding of its image. The entire tuple has one joint linear index. Extend a basis of the coordinate functionals seen in $X_B$ to a basis of those seen in $(X_A,X_B)$. Exactly the conditional rank many new functionals specify $X_A$ given $X_B$. Their values and the free symbols form a linear helper. The common string and every pure capacity can use coordinate maps. This yields a storage space of dimension $t+w$.

Normalized ranks are dense in the fixed-field section by rescaling as before. For the varying-field section the closure of the union of the normalized sections is exactly the normalized section of the closure of the union, again by dividing near total one. Continuity of the finite minimum gives $R_{\rm lin}=\sup_F R_F$. All powers in a particular construction use one field. Neither mixing ranks over different fields nor exchanging a supremum with the minimum over branches is needed.

\subsection{Polymatroids}

Take a normalized polymatroid $g$ on $V$. Use the unrounded real allocations and one common interval of length equal to the smallest branch total. Assign consecutive intervals in each branch as for the common string, intersecting with this common interval. To $g$ add the length of the union of the selected payload intervals. This defines a polymatroid on base and payload coordinates, since lengths of unions are submodular. Each branch covers the whole interval. The total rank has the desired value, and every capacity list has rank given its side at most the requested width.

Here is an explicit way to append the helpers. If the data have conditional rank at most $k$ given their side, let $C$ be the union of data and side. For each of the $k$ new elements $e$ in turn leave the current rank $r$ unchanged on old sets and put
\begin{equation}\label{eq:extension}
                 r'(S\cup\{e\})=\min\{r(S)+1,r(S\cup C)\}.
\end{equation}
This is the unit principal extension. Compare the clone formula in \citet[\S6.5, (14b)]{AN}. Monotonicity is immediate. For submodularity with $e$ on just one side, apply old submodularity using whichever choice attains the minimum there. If both sets contain $e$, use the same rule on intersection and union for matching choices. For mixed choices charge the added one to the intersection and adjoin $C$ to the union. Old monotonicity on the intersection completes the inequality.

Each helper is spanned by $C$. The rank of the side and accumulated helpers increases by one at each step until reaching the rank of $C$, with a possibly fractional final step. Thus they span the data in $k$ steps. Earlier dependencies persist. This includes the joint helper and proves equality in \eqref{eq:gamma} for polymatroids.

\section{One receiver at each vertex}

We give details of the value transfer, including the relaxation. For a graph on $v$ vertices,
\begin{equation}\label{eq:dual}
                            \beta_K=v-\gamma_K .
\end{equation}
For unrestricted codes, a largest broadcast fiber gives one inequality. For the other, take a storage set of size $M$ in the additive space of $Q=2^{tv}$ words. At most $\lceil(Q/M)(1+\ln Q)\rceil$ translates cover the space, since that many independent uniform shifts leave an expected number of uncovered words below one. Send the first covering index. Each receiver subtracts the shift from its known words, applies its storage recovery, and adds the shift back. Taking powers first removes the logarithmic overhead in rate. This is the storage and index coding duality \citep{Riis,AK}. For a field a storage subspace is exactly a possible kernel of a valid linear broadcast. The rate follows by rank-nullity. For the relaxation \eqref{eq:dual} is the definition.

\begin{lemma}[Share replacement]\label{lem:lift}
Suppose each of $m$ coordinates has $d_j\ge1$ requests, in total $s=\sum_j d_j$. Make one main per coordinate and one share per request. A main sees its own shares. Each share sees its siblings and the mains in that request's known set. On the resulting graph $G$ of $m+s$ vertices,
\begin{equation}\label{eq:shift}
             \gamma_K(G)=s-m+\gamma_K(\text{old}).
\end{equation}
\end{lemma}

The construction and operational equality follow from \citet[\S2.2, (2b), and \S5.1]{AN}. The share rank below extends the matroid formula in its \S4.1, Proposition~6. We use the repair from its \S4.3.

\begin{proof}
Given a storage word, make each main equal to the sum of its shares, using binary or field addition. All but one share of each main are free. Since the old known set recovers the main, the siblings then give the remaining share.

For an old feasible polymatroid $g$, take a set of vertices containing mains $A$ and $t_j$ shares from bundle $j$. Give it rank
\[
          \sum_j\min(t_j,d_j-1)+g\big(A\cup\{j:t_j=d_j\}\big).
\]
A new main contributes its marginal in $g$ unless already represented. A new share contributes one until the last share of its bundle, which contributes the corresponding marginal in $g$, possibly zero. These increments are nonnegative, at most one, and decrease as the initial set grows. This proves feasibility of the rank axioms. The main and share recoveries follow from the formula and the old requests. Thus the lower bound in \eqref{eq:shift} holds in all cases.

For the converse write $X$ for the mains, $T_j$ for the shares of $j$ and $T$ for all shares. Use the rank of a feasible polymatroid, of a uniform storage law, or of a storage subspace, in normalized units. With $B$ the old known set and $W$ the siblings of its request, $W,X_B$ determine the missing share and $X_j$. Therefore
\begin{align*}
 H(X_j\mid X_B)
 &\le H(W\mid X_B)-H(W\mid X_B,X_j)\\
 &\le H(W)-H(W\mid X)
 \le d_j-1-H(T_j\mid X).
\end{align*}
The first inequality is equality by the chain rule. The allowance on the right is common to all requests for $j$. It therefore bounds their maximum $u_j$ on the left. Summing over $j$ and using conditional subadditivity gives
\begin{equation}\label{eq:repair}
           H(X,T)\le s-m+H(X)-\sum_j u_j .
\end{equation}

We recall why the last two terms are at most the old storage value. For a uniform storage law on the new graph the projected main law is rational. Take joint types of that law of growing length $\ell$, with denominator divisibility, on old words of width $\ell t$. At any request for $j$ the number of possible target words given the side is at most $2^{\ell t u_j}$ by the conditional type bound. Indeed under independent draws from the one-letter conditional law each possible completion of that type has probability $2^{-\ell t H(X_j\mid X_B)}$. Randomly bin the words at $j$ independently and uniformly with $\lceil \ell t u_j+\sqrt\ell\rceil$ bits, using the same binning for all its requests. At a fixed tuple the probability of any collision with an alternative target at any request is at most $s2^{-\sqrt\ell}$. Some binning thus leaves a fraction tending to one unambiguous. In that part retain the most populous vector of bins. The old requests hold, and the lower bound on normalized log-size tends to $H(X)-\sum_j u_j$.

For a subspace the target differences possible at zero side form a space of dimension $tH(X_j\mid X_B)$. On $\ell$ copies use one random linear map per main of output dimension $\lceil\ell t u_j+\sqrt\ell\rceil$. With probability at least $1-s|F|^{-\sqrt\ell}$ none of these maps kills any nonzero difference for any of its requests. Intersect the kernels on the copied main space. This loses at most the sum of the output dimensions and gives an old storage subspace.

For polymatroids let $f$ be the restriction to the mains and put
\[
                 p(A)=\min_{S\supseteq A}\big(f(S)-\sum_{j\in S}u_j\big).
\]
This is increasing and submodular by taking unions and intersections of minimizers. Adding $j$ to a minimizer costs at most one and costs at most zero when the set includes a known set for $j$. Thus $p-p(\varnothing)$ is feasible, with total at least $H(X)-\sum_j u_j$. The same proof works if each $u_j$ in \eqref{eq:repair} and in this repair is replaced by the common allowance $d_j-1-H(T_j\mid X)$. This proves \eqref{eq:shift}, including varying fields by taking suprema.
\end{proof}

\subsection{The size bound and the affine constants}

Every old position has a request. The joint helper and its base coordinates recover one another, every unit is constrained by its helper, every halving includes all three new coordinates in capacity lists, and every helper has a reverse request. All these lists use disjoint target and side sets. By \eqref{eq:dual}, \eqref{eq:shift} and equality in \eqref{eq:gamma},
\[
         \beta_K(G)=2m-1-k-\frac{N+dR_K}{D},\qquad
                   a=2m-1-k-N/D,\qquad b=d/D .
\]

Let $n=|V|$, let $\ell$ be the number of branches, and put $r=\sum_i r_i$. Each weighted list has at most $4L$ payloads, $L(L+4)$ helpers and $L(n+3L+10)$ requests. Indeed at step $j$ there are at most $4j$ old payloads. A new unit costs at most $n+2$ requests and one helper. The three capacities together cost at most $6j+11$ requests and $2j+4$ helpers. Summing proves the bounds. Individual padding units use two positions and two requests each. The cycle adds at most one request per payload, so
\begin{equation}\label{eq:size}
                  m+s\le 2(n+1)+rL(n+4L+22)+5\ell k .
\end{equation}
All neighbor sets can be written explicitly in polynomial time. The product of the input denominators suffices for $d$, so its bit length and $L$ are polynomial in the input length. This proves Theorem~\ref{th:main}.

\section{Two examples}

\lead{Four branches.}
On two sites take $h_1,h_2,h_{12}-h_1,h_{12}-h_2$. Since $h_{12}=1$, the best minimum is at most $1/2$, attained by two independent equal parts in all four families. Take $d=1$, $L=2$ and $N=1$. The first two branches each receive the extra weighted free term. All four now have two weighted lists and $k=9$. A weight-one list reads the bits $1,0$. Its fractional contribution goes from zero to $u/2$ and then $u/4$. With one final free unit in each branch the construction gives $m=155$, $s=307$ and rate $2397/8$ on $462$ vertices.

\lead{A non-Shannon gap.}
Write $I(A;B\mid C)=h(AC)+h(BC)-h(C)-h(ABC)$, using juxtaposition for union, and omit the conditioning bar for an empty context. On four sites take the single form
\[
 \Psi=2I(A;B)-I(C;D)-I(C;AB)-3I(A;B\mid C)-I(A;B\mid D).
\]
Here $D$ as a site name is local to the example. The Zhang--Yeung inequality \citep{ZY,DFZ} states that $\Psi\le0$ on entropy profiles. Linear ranks are scaled entropies of uniform subspaces. Independent coordinates attain zero, so the first three maxima are all zero.

For polymatroids the exact maximum is $1/4$. Before normalization give the singletons value two, every pair value three except $CD$ of value four, and all larger sets value four. The increments are decreasing, since an increment on a singleton is one or two, on a pair zero or one, and on a triple zero. Here $\Psi=1$. The same obstruction up to permutation occurs in \citet[\S7.1]{AN} for another graph. For the matching upper bound put $J_{ij|S}=I(i;j\mid S)$. Expansion gives the certificate
\begin{align*}
 h(ABCD)-4\Psi
 &=\sum_i h(i\mid V\setminus\{i\})
      +5(J_{AB|C}+J_{AC|B}+J_{BC|A})\\
 &\quad +J_{AB|D}+J_{AD|B}+J_{BD|A}+3J_{AB|CD}\\
 &\quad + I(C;D)+2(J_{CD|A}+J_{CD|B}).
\end{align*}
Each summand is nonnegative. Collect all coefficients of $\Psi$ before compiling. With $d=1$ we have $P_1=N_1=11$, $L=5$, $k=111$, $m=640$ and $s=1227$. Thus on this graph of $1867$ vertices,
\[
             \beta=\beta_F=\beta_{\rm lin}=\frac{37365}{32},
       \qquad \beta_{\rm Shannon}=\frac{37365}{32}-\frac1{128}.
\]
The equality holds for every finite field $F$. The example illustrates preservation of the size of a gap after applying the known scale factor. It makes no claim of minimal graph size.

\section{Verification and contributions}

The companion \href{https://github.com/joshnunley/entropy-graph/tree/v1.0.0}{\texttt{joshnunley/entropy-graph}, version 1.0.0} contains the generator, Lean sources and replay instructions. In Lean, \texttt{Program.converse} derives the storage upper bound from the generated requests for admissible branches. It takes the normalized family membership, nonempty section and objective upper bound in cleared units as inputs. \texttt{Program.size\_graph} bounds the graph size with fresh share labels and a request for every coordinate. The varying-field step is checked as an equivalence of upper bounds for an arbitrary union of families closed under normalization.

Lean also verifies the branch lengths, rounding and clipping, the addition of disjoint helper sets to a given rank, and both directions of the polymatroid share replacement (\texttt{Lift.exact\_shift}). The assembly of the interval rank, relation of program labels to the paper, coefficient preprocessing, entropy and subspace realizations, coding arguments and passage to operational limits remain written proofs. The generator is separate from Lean. Exact tests check the two examples, including the coefficients of the Shannon certificate, and selected finite instances.

Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed extensively to the arguments, literature review, manuscript, programs and formal verification. Model review is separate from human checking.

\small
\setlength{\bibsep}{3pt}

\end{document}